\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem*{conjecture}{Conjecture (Brethouwer and Fokkink)}
\newcommand{\Prob}{\Pr}

\title{Searching the easy place last: a counterexample to a conjecture on backjumping in search and rescue games}
\author{Vamshi Jandhyala}
\date{29 November 2026\\[2pt] \small Preprint v1, \href{https://doi.org/10.5281/zenodo.24657488}{doi:10.5281/zenodo.24657488}; \texttt{github.com/jvvk/mathematics}, tag \texttt{backjumping-counterexample-v1}}

\begin{document}
\maketitle

\begin{abstract}
In a search and rescue game a Searcher visits locations one at a time, every visit must succeed for the mission to
continue, and a Hider chooses the location to be rescued. Brethouwer and Fokkink studied the version in which the
visits succeed or fail in a correlated way described by a tree, and conjectured that when the correlations are
negative, some optimal Searcher strategy uses a ``backjumping'' search, which always moves to a part of the tree it has
not yet visited. We give a five-location example in which no optimal Searcher strategy uses a backjumping search at
all. The reason is simple: one location is easy and rarely chosen by the Hider, so the Searcher prefers to visit it
late, while backjumping forces it into the first two visits.
\end{abstract}

\section{The game}

A rescue team has to visit several locations. At each visit something can go wrong, and if it does the mission ends.
Somewhere among the locations is the person to be rescued, placed by an adversary who wants the rescue to fail. The
team chooses the order of visits; the adversary chooses the location.

This is the search and rescue game of Lidbetter \cite{Lidbetter}. To make it precise, let $X$ be a finite set of
locations and let $(\beta_x)_{x\in X}$ be random variables taking the values $0$ and $1$, where $\beta_x=1$ means that
the visit to $x$ succeeds. For $S\subseteq X$ write $\Prob(S)$ for the probability that every visit in $S$ succeeds.
The Searcher picks an order $\sigma=(\sigma_1,\dots,\sigma_n)$ of the locations, the Hider picks a location $h$, and if
$h=\sigma_k$ the Searcher receives
\[
  \Prob(\{\sigma_1,\dots,\sigma_k\}),
\]
the probability that every visit up to and including the one to $h$ succeeds. The Hider receives the rest. Both
players may randomise, and the value of the game is the payoff the Searcher can guarantee. Brethouwer and Fokkink
\cite{BF} call this the OSR game on an unordered set: any order of visits is allowed.

When the $\beta_x$ are independent the game has an explicit solution, due to Lidbetter \cite[Theorem~3]{Lidbetter};
see also \cite[Section~3]{BF}. The interesting case is when the visits are correlated.

\section{Correlated visits and the conjecture}

Brethouwer and Fokkink \cite[Section~4]{BF} considered correlations organised by a binary tree with the locations at
its leaves. Each internal node splits its leaves into two sets $A$ and $B$, and the condition, which they call co-independence
\cite[Definition~8]{BF}, says roughly that each location in $A$ tells you the same about $B$ and each location in $B$
the same about $A$. A distribution is completely reducible when every set of two or more locations splits this way
\cite[Definition~9]{BF}. Their Theorem~11 shows that such a distribution is described by numbers on the edges of a
tree, including one incoming edge at the root: $\Prob(S)$ is the product of the numbers on the edges that join the
leaves in $S$ to the top of that root edge. The number on the edge into an internal node whose children are $A_0$ and
$A_1$, and whose sibling is $\bar A$, is the Bayesian factor
\[
  \frac{\Prob(a_0\mid \bar a)}{\Prob(a_0\mid a_1)},\qquad a_0\in A_0,\ a_1\in A_1,\ \bar a\in\bar A .
\]
A factor above one says that a success in the other child makes $a_0$ less likely to succeed than a success further
away does: nearby successes compete.

When all factors are at most one, Lidbetter's solution applies and an optimal Searcher strategy mixes depth-first
searches, which finish the nearby locations before moving away \cite[Corollary~12]{BF}. When all factors are at least
one, nearby successes compete, and the natural guess is the opposite kind of search.

A search is \emph{backjumping} \cite[p.~13]{BF} if at every internal node, with its leaves split into $A$ and $B$, the
first two visits among the leaves below that node go to different sides: once the search has entered $A$, it visits
$B$ before returning to $A$. For the tree in Figure~\ref{fig:tree}, the order $0,1,3,2,4$ is backjumping; the order
$1,3,0,4,2$ is not, because at the root its first two visits, $1$ and $3$, both lie on the same side.

The first version of \cite{BF} conjectured that a mixture of backjumping searches is optimal. Numerical experiments
showed this to be false, and the second version, also Conjecture~7.14 in Brethouwer's thesis \cite{Thesis}, asks for
less:

\begin{conjecture}[{\cite[Conjecture~14]{BF}}]
Consider the OSR game with a completely reducible distribution with all Bayesian factors $\ge 1$. An optimal Searcher
strategy contains a pure strategy that is backjumping.
\end{conjecture}

Here ``contains'' means that the backjumping order is played with positive probability. The example below shows
that even this weaker statement fails.

\section{The example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  level distance=13mm,
  level 1/.style={sibling distance=50mm},
  level 2/.style={sibling distance=26mm},
  level 3/.style={sibling distance=13mm},
  inner/.style={circle,fill=black,inner sep=1.4pt},
  leaf/.style={circle,draw,minimum size=6.5mm,inner sep=0pt,font=\small},
  lab/.style={font=\footnotesize,fill=white,inner sep=1pt}]
\node[inner] {}
  child {node[leaf] {0} edge from parent node[lab,left] {$\tfrac{9}{10}$}}
  child {node[inner] {}
    child {node[inner] {}
      child {node[leaf] {1} edge from parent node[lab,left] {$\tfrac25$}}
      child {node[leaf] {2} edge from parent node[lab,right] {$\tfrac25$}}
      edge from parent node[lab,left] {$\tfrac32$}}
    child {node[inner] {}
      child {node[leaf] {3} edge from parent node[lab,left] {$\tfrac14$}}
      child {node[leaf] {4} edge from parent node[lab,right] {$\tfrac14$}}
      edge from parent node[lab,right] {$\tfrac32$}}
    edge from parent node[lab,right] {$t$}};
\end{tikzpicture}
\caption{The example, with $t=\tfrac{101}{100}$. The probability that every visit in a set $S$ succeeds is the product
of the numbers on the edges joining the root to the leaves of $S$, each edge counted once. The three internal factors
$\tfrac32,\tfrac32,t$ are all greater than one.}
\label{fig:tree}
\end{figure}

There are five locations: an easy one, $0$, and two pairs, $\{1,2\}$ and $\{3,4\}$. Let $t=\frac{101}{100}$. Reading
Figure~\ref{fig:tree}, the success probabilities are
\[
  \Prob(S)= \Bigl(\tfrac{9}{10}\Bigr)^{[0\in S]}\; t^{[S\text{ meets }\{1,2,3,4\}]}\; a\bigl(|S\cap\{1,2\}|\bigr)\;
  b\bigl(|S\cap\{3,4\}|\bigr),
\]
where $[\cdot]$ is $1$ when the condition holds and $0$ otherwise, and
\[
  a(0)=1,\quad a(1)=\tfrac35,\quad a(2)=\tfrac{6}{25},\qquad b(0)=1,\quad b(1)=\tfrac38,\quad b(2)=\tfrac{3}{32}.
\]
In words: the visit to $0$ succeeds with probability $\frac{9}{10}$, independently of the others. Within a pair, the
first visit is fairly likely to succeed and the second much less so: given that $1$ succeeded, $2$ succeeds with
probability $\frac25$, against $\frac{303}{500}\approx0.61$ beforehand, and given that $3$ succeeded, $4$ succeeds with
probability $\frac14$, against $\frac{303}{800}\approx0.38$.

\begin{lemma}\label{lem:valid}
This is a genuine probability distribution of five random variables. It is completely reducible, its tree is the one
in Figure~\ref{fig:tree}, and its Bayesian factors are $\frac32$, $\frac32$ and $\frac{101}{100}$.
\end{lemma}

\begin{proof}
\emph{A genuine distribution.} Take $\beta_0$ independent with $\Prob(\beta_0=1)=\frac{9}{10}$. For the other four,
start from two independent pairs: $(\beta_1,\beta_2)$ takes the values $00,10,01,11$ with probabilities
$\frac{1}{25},\frac{9}{25},\frac{9}{25},\frac{6}{25}$, and $(\beta_3,\beta_4)$ with probabilities
$\frac{11}{32},\frac{9}{32},\frac{9}{32},\frac{3}{32}$. This gives the formula above with $t=1$, under which all four
fail with probability $\frac{1}{25}\cdot\frac{11}{32}=\frac{11}{800}$. Now move a little probability from ``all four
fail'' to the other fifteen patterns, multiplying each of their probabilities by $t$. This needs
$t\cdot\frac{789}{800}\le1$, which holds for $t=\frac{101}{100}$, and it multiplies $\Prob(S)$ by $t$ for every nonempty
$S\subseteq\{1,2,3,4\}$, which is the formula above.

\emph{Complete reducibility.} If a node splits its leaves into $A$ and $B$, the formula gives
$\Prob(U\cup W)=\Prob(U)\Prob(W)/w$ for nonempty $U\subseteq A$ and $W\subseteq B$, where $w$ is the product of the
numbers on the edges above the node ($w=1$ at the root, $t$ at the block, $\frac{3t}{2}$ at each pair). From this,
$\Prob(U\mid W)=\Prob(U)/w$ does not depend on $W$, and $\Prob(U\mid a,b)=\Prob(U\cup\{a\})/\Prob(a)=\Prob(U\mid a)$ for
$a\in A$, $b\in B$; with the symmetric identities these are the conditions of co-independence
\cite[Definition~8]{BF}, the conditioning sets taken nonempty. For an arbitrary set $Y$ of two or more locations, take
the lowest node whose two children both meet $Y$; the same identities, restricted to $Y$, split $Y$ co-independently.

\emph{The factors.} By \cite[Theorem~11]{BF} the factor on the node $\{1,2\}$ is
$\Prob(1\mid3)/\Prob(1\mid2)=\frac35\big/\frac25=\frac32$, on $\{3,4\}$ it is
$\Prob(3\mid1)/\Prob(3\mid4)=\frac38\big/\frac14=\frac32$, and on $\{1,2,3,4\}$ it is
$\Prob(1\mid0)/\Prob(1\mid3)=\frac{3t}{5}\big/\frac35=t$.

\emph{The tree is forced.} In any such tree, $\Prob(i)\Prob(j)/\Prob(\{i,j\})$ is the product of the numbers on the
edges shared by the paths from the root to $i$ and to $j$. Here this quantity is $1$ when one of $i,j$ is $0$, it is
$t$ for one location from each pair, and $\frac{3t}{2}$ within a pair. With all factors at least one, these products do not decrease as the shared path gets longer, and here they take
three different values, so $0$ must split off at the root and the pairs must split next. (This is why
$t$ is taken slightly above one. At $t=1$ the location $0$ is independent of everything, and a different tree also
describes the same distribution.)
\end{proof}

\section{The result}

\begin{theorem}\label{thm:main}
In the game of Section~3, no optimal Searcher strategy plays a backjumping order with positive probability. So the
conjecture of Brethouwer and Fokkink is false.
\end{theorem}

The proof exhibits a strategy for each player and checks that they guarantee the same payoff,
\[
  V=\frac{57946023}{306400000}\approx 0.18912 .
\]

\emph{The Hider.} Hide at $0,1,2,3,4$ with probabilities proportional to $5,54,54,135,135$, that is, mostly at the
hard locations $3$ and $4$, and very rarely at the easy location $0$. Call this strategy $x^*$. Against $x^*$, the
Searcher's payoff from an order depends only on its pattern: which visits go to $0$, which to the pair $\{1,2\}$
(written $a$), and which to $\{3,4\}$ (written $b$). There are thirty patterns, listed in the appendix with their
exact payoffs. For example, the order $1,3,0,4,2$ has pattern $ab0ba$, and earns
\[
  \frac{54\cdot\frac{303}{500}+135\cdot\frac{909}{4000}+5\cdot\frac{8181}{40000}+135\cdot\frac{8181}{160000}
  +54\cdot\frac{8181}{400000}}{383}=V .
\]
The largest entry in the table is $V$. So against $x^*$ no order earns more than $V$, and the value of the game is at
most $V$.

\emph{The Searcher.} Play the five orders in Table~\ref{tab:searcher} with the probabilities shown. Each column of the
table gives, for one hiding place, the payoff from each order; the weighted average of every column is exactly $V$.
So this strategy earns $V$ wherever the Hider hides, and the value of the game is at least $V$.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lr ccccc@{}}
\toprule
order & weight $\times 1828265820$ & hide at $0$ & at $1$ & at $2$ & at $3$ & at $4$\\
\midrule
$1,3,0,4,2$ & $314581077$ & $\frac{8181}{40000}$ & $\frac{303}{500}$ & $\frac{8181}{400000}$ & $\frac{909}{4000}$ & $\frac{8181}{160000}$\\
$2,4,0,3,1$ & $131904031$ & $\frac{8181}{40000}$ & $\frac{8181}{400000}$ & $\frac{303}{500}$ & $\frac{8181}{160000}$ & $\frac{909}{4000}$\\
$2,4,3,0,1$ & $183622172$ & $\frac{8181}{160000}$ & $\frac{8181}{400000}$ & $\frac{303}{500}$ & $\frac{909}{16000}$ & $\frac{909}{4000}$\\
$3,2,0,4,1$ & $597741207$ & $\frac{8181}{40000}$ & $\frac{8181}{400000}$ & $\frac{909}{4000}$ & $\frac{303}{800}$ & $\frac{8181}{160000}$\\
$4,1,0,3,2$ & $600417333$ & $\frac{8181}{40000}$ & $\frac{909}{4000}$ & $\frac{8181}{400000}$ & $\frac{8181}{160000}$ & $\frac{303}{800}$\\
\bottomrule
\end{tabular}
\caption{An optimal Searcher strategy. The weights add up to $1828265820$, and each column's weighted average is $V$.}
\label{tab:searcher}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The two strategies above show that the value is $V$, that $x^*$ is an optimal Hider strategy, and that the Searcher
strategy of Table~\ref{tab:searcher} is optimal.

Now let $y$ be any optimal Searcher strategy. Against $x^*$ it earns at least $V$, because it earns at least $V$
against every hiding place. Its payoff against $x^*$ is also the $y$-weighted average of the payoffs of the orders it
uses, each of which is at most $V$. So every order that $y$ plays with positive probability earns exactly $V$ against
$x^*$.

The appendix shows that the orders earning $V$ against $x^*$ are those with patterns $bab0a$, $ba0ba$, $abb0a$ and
$ab0ba$. In all of them the location $0$ is visited third or fourth. A backjumping order, by its condition at the root,
visits $0$ first or second. So no backjumping order earns $V$ against $x^*$, and $y$ plays none of them.
\end{proof}

The margin is not tiny. The best backjumping orders, such as $3,0,1,4,2$ (pattern $b0aba$), earn
$\frac{57509703}{306400000}$ against $x^*$, about $0.75\%$ less than $V$.

\section{What goes wrong}

The best searches in the example do backjump below the root: their first two visits among $1,2,3,4$ go to different
pairs, just as the conjecture's intuition suggests. What they will not do is visit the easy location early. A
visit to $0$ succeeds nine times in ten, but it multiplies every later payoff by $\frac{9}{10}$, and the Hider is
almost never there. So the Searcher prefers to postpone it until after the hard locations have had their chance.
Backjumping at the root insists on the opposite, since the root separates $0$ from everything else.

A first guess at a repair, requiring backjumping only below the root, also fails: put a location that always succeeds
above the whole example, as a new root with the example as its other child. All factors stay at least one, the Hider
strategy extends with weight zero on the new location, the five Searcher orders extend by visiting it first, and the
value is still $V$; an order that backjumps below the new root backjumps on the old tree, and so earns at most
$\frac{57509703}{306400000}<V$ against the extended Hider strategy. Which form of the backjumping intuition survives
is open.

\appendix
\section{Payoffs against the Hider strategy $x^*$}

Each row gives a pattern of visits ($0$ for location $0$, $a$ for a visit to $\{1,2\}$, $b$ for a visit to $\{3,4\}$)
and the payoff, multiplied by $306400000$, of every order with that pattern against $x^*$. Every row can be checked
from the formula for $\Prob(S)$ in Section~3, as in the worked example. Backjumping orders are exactly those whose
pattern has $0$ in the first two places and whose first two letters other than $0$ differ; they are marked BJ.

\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lrl@{\qquad}lrl@{}}
\toprule
pattern & payoff & & pattern & payoff & \\
\midrule
$bab0a$ & 57946023 & & $0abab$ & 54993042 & BJ\\
$ba0ba$ & 57946023 & & $0baab$ & 54993042 & BJ\\
$abb0a$ & 57946023 & & $bba0a$ & 54673623 & \\
$ab0ba$ & 57946023 & & $bbaa0$ & 54649080 & \\
$baba0$ & 57921480 & & $bb0aa$ & 54564543 & \\
$abba0$ & 57921480 & & $b0baa$ & 54564543 & \\
$b0aba$ & 57509703 & BJ & $0bbaa$ & 52710543 & \\
$ba0ab$ & 57283362 & & $aabb0$ & 49004190 & \\
$ab0ab$ & 57283362 & & $aab0b$ & 49004190 & \\
$baab0$ & 57185190 & & $a0abb$ & 48829662 & \\
$baa0b$ & 57185190 & & $aa0bb$ & 48567870 & \\
$abab0$ & 57185190 & & $0aabb$ & 47630142 & \\
$aba0b$ & 57185190 & & & & \\
$a0bba$ & 56855223 & BJ & & & \\
$b0aab$ & 56847042 & BJ & & & \\
$a0bab$ & 56192562 & BJ & & & \\
$0baba$ & 55655703 & BJ & & & \\
$0abba$ & 55655703 & BJ & & & \\
\bottomrule
\end{tabular}
\end{center}

\section*{Formal verification and AI use}

Lemma~\ref{lem:valid} and Theorem~\ref{thm:main} are checked in Lean~4 with Mathlib in exact rational arithmetic (\texttt{lean/} in the accompanying archive): the explicit distribution, complete
reducibility and the uniqueness of the tree from Definitions~8 and~9 of \cite{BF}, the three Bayesian factors, both
optimal strategies, and the fact that every optimal Searcher strategy gives probability zero to every backjumping
order. The example was found by Claude (Anthropic), which also wrote the Lean formalisation; Codex (OpenAI) checked it
independently and supplied the explicit form of the distribution and the repair-fails remark in Section~5. The author
takes responsibility for the content.


\begin{thebibliography}{9}
\bibitem{BF} J.-T. Brethouwer and R. Fokkink, Search and rescue on a poset, arXiv:2312.06622, v1 (8 December 2023)
  and v2 (13 March 2024).
\bibitem{Thesis} J.-T. F. Brethouwer, Contemporary Conflicts and Crises: A Mathematical Approach, PhD thesis, Delft
  University of Technology, 2024, doi:10.4233/uuid:617757b7-32d2-4bac-8be3-5a6a13e6e710.
\bibitem{Lidbetter} T. Lidbetter, Search and rescue in the face of uncertain threats, European J. Oper. Res. 285
  (2020) 1153--1160, doi:10.1016/j.ejor.2020.02.029.
\end{thebibliography}
\end{document}